\documentclass[10pt,twocolumn,letterpaper]{article}
\usepackage[top=0.95in,bottom=1.0in,left=0.82in,right=0.82in,columnsep=0.3in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amsthm}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype}
\usepackage{booktabs,array,tabularx}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{titlesec}
\usepackage{caption}
\usepackage[hyphens]{url}
\definecolor{linkc}{rgb}{0.0,0.36,0.52}
\usepackage[colorlinks=true,linkcolor=linkc,citecolor=linkc,urlcolor=linkc,
  pdftitle={When May a Committee Sign? Vote-attached lower bounds and post-decision lattice and hash quorum signatures for BFT consensus},
  pdfauthor={Ember Arlynx},
  pdfsubject={Release 1 (2026-12-23), revised 2026-12-26}]{hyperref}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,decorations.pathreplacing}
\tikzset{
  >={Stealth[length=1.7mm,width=1.3mm]},
  every picture/.style={line width=0.5pt,font=\footnotesize},
  lbl/.style={font=\scriptsize,inner sep=1pt},
  bx/.style={draw,align=center,inner sep=3pt,font=\scriptsize},
  grey/.style={fill=black!16},
  faint/.style={draw=black!45,text=black!55},
}

\titleformat{\section}{\Large\bfseries}{\thesection}{0.8em}{}
\titleformat{\subsection}{\large\bfseries}{\thesubsection}{0.7em}{}
\titlespacing*{\section}{0pt}{2.2ex plus .6ex minus .2ex}{1.1ex}
\titlespacing*{\subsection}{0pt}{1.7ex plus .5ex minus .2ex}{0.8ex}
\setlist{nosep,leftmargin=1.6em}
\newtheoremstyle{result}{0.9ex}{0.6ex}{}{}{\bfseries}{.}{0.5em}{}
\theoremstyle{result}
\newtheorem{res}{Result}
\newtheorem{athm}{Theorem}

\newcommand{\GF}{\mathrm{GF}}
\newcommand{\Adv}{\mathrm{Adv}}
\newcommand{\euf}{\mathrm{euf}}

\newcommand{\isa}[1]{\relax\ifmmode\text{\small\ttfamily #1}\else{\small\ttfamily\begingroup\def\_{\char`\_\allowbreak}#1\endgroup}\fi}
\newcommand{\lean}[1]{\relax\ifmmode\text{\small\ttfamily #1}\else{\small\ttfamily\begingroup\def\_{\char`\_\allowbreak}#1\endgroup}\fi}
\newcommand{\para}[1]{\smallskip\noindent\textbf{#1}\quad}

\newcommand{\rpart}[1]{\par\smallskip\noindent\emph{#1}\ }

\begin{document}

\twocolumn[{%
\begin{center}
{\LARGE\bfseries When May a Committee Sign?\par}
\vspace{0.6ex}
{\large Vote-attached lower bounds and post-decision lattice and hash quorum signatures for BFT consensus\par}
\vspace{1.6ex}
{\large Ember Arlynx\par}
\vspace{0.3ex}
{\small \texttt{ember@ember.software} \quad$\cdot$\quad ORCID 0009-0002-3750-9516\par}
\vspace{0.2ex}
{\small 23 December 2026, revised 26 December 2026 \quad$\cdot$\quad \emph{IACR AI Policy: Predominantly AI-generated work}\par}
\vspace{0.2ex}
{\small \texttt{hexagon:2612.06843v2} \quad$\cdot$\quad \href{https://doi.org/10.5281/zenodo.25568675}{\texttt{doi:10.5281/zenodo.25568675}} (all versions)\par}
\end{center}
\vspace{0.6ex}
{\small\noindent\textbf{Abstract.}\quad
A Byzantine-fault-tolerant committee of $n = 3f + 1$ validators often signs consensus outcomes for external verifiers
that hold only the committee's verification key. We prove vote-attached timing lower bounds and present two
post-quantum signing constructions under a sufficient post-decision signing discipline. First, attaching partial
signatures of an un-rounded outcome to Tendermint precommits is insecure for every $f \ge 1$ and every reconstruction
threshold $k \le 3f + 1$: in a six-round execution under static corruption of $f$ validators, the adversary obtains all
$3f + 1$ valid shares and reconstructs a verifiable signature on an outcome that is never decided, whereas round-bound
precommit signing at any $k \le 2f + 1$ yields a valid signature in a state where zero validators have decided
(machine-checked in Isabelle/HOL). Emitting partial signatures only once a validator holds a consensus decision (the
decision rule) is sufficient to prevent premature and undecided reconstruction, reducing multi-slot unforgeability
across $M$ slots and $f$ adaptive corruptions in Isabelle/CryptHOL with loss $M$ to single-key EUF-CMA security over an
ideal Shamir functionality. Second, we construct a Module-LWE threshold signature scheme that commits $166$-column
discrete Gaussian pools before consensus, derives a message-bound Gaussian selector before hashing the effective
syndrome, and signs in one post-decision broadcast with durable $(n - f)$ pre-sign locks against forked-log pool reuse,
exact integer cyclotomic-trace caps, universal rank-$9$ BDLOP share attribution, and erasure-free sum-only dealer
exchangeability. External verifiers need only a $19{,}760$-byte key and a $39{,}464$-byte signature verifying in
$0.58$~ms at every committee size; on the aggregate signing interface we prove an unconditional classical random-oracle
reduction to decisional Module-LWE and homogeneous Module-SIS (sized at $157.7$--$219.0$ classical / $143.1$--$198.8$
quantum Core-SVP bits across all evaluated instances through $n = 2{,}000$), while full adaptive threshold security
remains conditional on open joint simulation of per-seat BDLOP anchors and per-dealer norm projections. For large
committees, a sortition cohort of about $390$ dealers checked by a $384$-row, four-projection degree-and-norm audit
lowers expected per-validator pool dealing traffic at $n = 100{,}000$ by $317.5\times$ ($757.3$ to $2.39$~GiB; adaptive
cohort survivorship and dealing soundness assume an ideal verifiable ticket shuffle, sender-anonymous channels,
pre-vote ticket delivery, and a common fixed-table audit), with the fixed-set $2^{-128}$ subset-counting survivor and
binomial-tail bounds, rank-closed cut closure, fixed-cohort sum exchangeability, and coset-NTT share evaluation
machine-checked in Lean~4. Third, setup-free durable-puncture WOTS+C quorum signatures over $56$-byte epoch roots sign
at $2{,}606$~bytes ($5.17$~ms verify) or $4{,}334$~bytes ($0.63$~ms verify) for $n = 4$.\par}
\vspace{2.5ex}
}]

\section{Introduction}\label{sec:intro}

A cross-chain treasury contract on an external network holds $1{,}000$ coins controlled by a four-validator committee,
of whom at most one may be corrupt. If the committee's blockchain decides at height 100 that payout batch $A$ settles,
the treasury contract should accept a signature on the voucher $(100, A)$ and transfer the coins. If the chain decides
batch $B$ instead, no valid signature on $(100, A)$ may ever exist. The treasury contract tracks neither the
committee's rounds nor its internal votes: it stores one public verification key $\mathit{vk}$ and executes any
voucher carrying a valid signature under $\mathit{vk}$. We ask when an honest validator may publish its partial
signature, and how to instantiate the signature against quantum adversaries across committee sizes from $n = 4$ to
$n = 100{,}000$.

Premature reconstruction of a threshold signature is more damaging than premature reconstruction of a threshold
decryption key. In threshold key release~\cite{arlynx2026when,boneh2025context}, an early share leak is a passive
confidentiality failure: an adversary that reconstructs a key before decision reads a ciphertext early, and if the
locked block later finalizes, the only loss was timing. In threshold signing for an external verifier, a reconstructed
signature $\sigma(m)$ is an active capability. Once an adversary holds $k$ partial signatures for a voucher $(100, A)$,
it submits $\sigma(100, A)$ to the external treasury contract and withdraws the funds irreversibly, even if the
committee's chain has not yet decided—or subsequently decides conflicting batch $B$.

Throughout, a committee consists of $n = 3f + 1$ validators running BFT consensus under partial synchrony (with
$f = \lfloor (n - 1)/3 \rfloor$ for general $n$). An adversary adaptively corrupts at most $f$ validators and schedules
all network deliveries and timeouts. At each height $h$ the chain decides one block, which determines an external
action $a$; we say the block \emph{realizes} $(h, a)$. A threshold or quorum signature scheme distributes signing
authority with reconstruction threshold $k$ ($f < k \le 2f+1$ for liveness without corrupt validators) so that an
external verifier holding $\mathit{vk}$ accepts $(m, \sigma)$ without inspecting consensus certificates.

Two properties are required of committee signing on consensus outcomes.
\begin{itemize}
\item \emph{Consensus-coupled unforgeability.} The adversary cannot produce a signature accepted by $\mathit{vk}$ on
  any payload $(h, a^*)$ that no honest validator has decided, even after obtaining signatures on decided outcomes and
  adaptively corrupting $f$ validators.
\item \emph{Single-message post-decision availability.} Given an honestly bounded certified pre-dealt signing pool
  (except with negligible Gaussian tail probability, or coordinated malicious norm overflow within the sparse audit
  slack; Section~\ref{sec:limits}) or an active epoch slot in Regime~B, once honest validators decide a block realizing
  $(h, a)$, one broadcast message per honest validator suffices to assemble a valid signature despite $f$ silent or
  actively malicious validators (using full anchor-carrying shares in sparse mode).
\end{itemize}
Section~\ref{sec:timing} proves in Isabelle/HOL that attaching partial signatures to Tendermint precommits violates
unforgeability for every $f \ge 1$ and $k \le 3f + 1$ when the external message omits the round, and produces a valid
external signature before any validator decides even when the round is included at $k \le 2f + 1$. Against these
vote-attached failures, we adopt the \emph{decision rule}—validators sign only once holding a consensus decision
(augmented in Regime~A with an $(n - f)$ durable pre-sign lock quorum against pool reuse on untrusted logs)—as a
sufficient post-finality signing policy for stateless external verifiers. Section~\ref{sec:lattice} constructs a
one-post-decision-message Module-LWE threshold signature scheme over certified discrete Gaussian pools ($75{,}306$-byte
partial signatures with rank-$9$ BDLOP attribution~\cite{baum2018more}, $39{,}464$-byte combined signatures,
$19{,}760$-byte stateless keys) together with an anonymous sortition cohort and a $384$-row, four-projection verifiable
dealing check for large committees. Section~\ref{sec:hash} presents a setup-free hash-only quorum signature scheme using
$56$-byte GGM/Merkle WOTS+C epoch roots and durable puncturing before send. Section~\ref{sec:security} proves the
multi-slot CryptHOL reduction over an ideal Shamir functionality, proves an unconditional classical-ROM reduction on the
aggregate signing interface to Module-LWE and Module-SIS (leaving full threshold unforgeability conditional on joint
simulation of per-seat BDLOP anchors and sparse norm projections), and evaluates concrete Core-SVP hardness;
Sections~\ref{sec:proved}--\ref{sec:limits} state formal results, isolated-core measurements, and scope boundaries.

\section{Timing lower bounds for vote-attached signatures}\label{sec:timing}

To eliminate a post-commit communication round, validator implementations frequently attach threshold signature shares
directly to consensus precommits (for example via CometBFT ABCI++ vote extensions~\cite{cometbft2026state}). In
Tendermint~\cite{buchman2018latest}, a validator precommits a block $v$ in round $r$ upon seeing $2f + 1$ prevotes (a
\emph{polka}) for $v$ in round $r$, simultaneously acquiring a lock on $(r, v)$, and decides $v$ only upon seeing
$2f + 1$ precommits for $v$ in one round.

The distributed-systems reason vote-attached signing fails for external vouchers lies in Tendermint's liveness rule for
overriding locks. Under partial synchrony, if fewer than $f + 1$ honest validators lock block $u$ in round $r$ while
timeouts prevent the remaining honest validators from seeing that polka, a permanent lock would halt the chain;
Tendermint therefore permits a polka for a conflicting block $w$ in a higher round $vr > r$ to unlock those validators.
Because each overridden lock already emitted a precommit carrying a partial signature on the voucher $(h, A)$ realized
by $u$, an adversary that delays messages can harvest honest partial signatures for $(h, A)$ across successive rounds,
at most $f$ per round, and then decide $w$.

\begin{figure*}[t]
\centering
\begin{tikzpicture}[x=1.0cm,y=0.68cm]
  \node[font=\footnotesize\bfseries] at (4.15, 4.55) {(a) Precommit-attached shares on $(100, A)$: external forgery};
  \draw[faint] (0.0, 0.2) rectangle (8.3, 4.15);

  \node[lbl,anchor=west] at (0.16, 3.7) {Val.\ 0 (hon.):};
  \node[bx] (v0r0) at (3.65, 3.7) {r0 precommit $u$: $\sigma_0(A)$};
  \node[bx,grey] (v0r5) at (7.0, 3.7) {r5 decide $w$};

  \node[lbl,anchor=west] at (0.16, 2.8) {Val.\ 1 (hon.):};
  \node[bx] (v1r2) at (3.65, 2.8) {r2 precommit $u$: $\sigma_1(A)$};
  \node[bx,grey] (v1r5) at (7.0, 2.8) {r5 decide $w$};

  \node[lbl,anchor=west] at (0.16, 1.9) {Val.\ 2 (hon.):};
  \node[bx] (v2r4) at (3.65, 1.9) {r4 precommit $u$: $\sigma_2(A)$};

  \node[lbl,anchor=west] at (0.16, 1.0) {Val.\ 3 (corr.):};
  \node[bx] (v3c) at (3.65, 1.0) {holds corrupt share $\sigma_3(A)$};

  \node[bx,align=center] (extA) at (7.0, 1.45) {Stateless bridge\\accepts $\sigma(100, A)$\\(undecided $u$!)};
  \draw[->] (v0r0.east) -- (5.55, 3.7) -- (5.55, 1.85) -- (extA.west);
  \draw[->] (v1r2.east) -- (5.55, 2.8) -- (5.55, 1.65) -- (extA.west);
  \draw[->] (v2r4.east) -- (5.55, 1.9) -- (5.55, 1.45) -- (extA.west);
  \draw[->] (v3c.east)  -- (5.55, 1.0) -- (5.55, 1.25) -- (extA.west);

  \node[font=\footnotesize\bfseries] at (12.85, 4.55) {(b) Decision rule + durable pool spend: only decided $B$ signed};
  \draw[faint] (8.7, 0.2) rectangle (17.0, 4.15);

  \node[bx] (r04) at (10.25, 2.95) {Rounds 0--4\\locks on $u$ overridden\\0 partial sigs sent};
  \node[bx,grey] (decw) at (12.90, 2.95) {Round 5\\validators decide $w$\\(realizes batch $B$)};
  \node[bx] (ratw) at (15.55, 2.95) {Send $(z_i,r_{z,i})$\\pool $\pi$ marked\\spent in \texttt{Durable}};
  \node[bx,grey] (extB) at (12.85, 1.05) {Combine $f{+}1 = 2$ valid shares $\to \sigma(100, B)$ (39,464 B, 0.584 ms verify)\\Exposure on undecided $(100, A)$: corrupt share $\sigma_3$ alone ($1 < k$)};

  \draw[->] (r04) -- (decw);
  \draw[->] (decw) -- (ratw);
  \draw[->] (ratw.south) -- (15.55, 1.75) -- (extB.north -| 15.55, 1.75);
\end{tikzpicture}
\caption{The four-validator treasury bridge at height 100 ($n = 4, f = 1$; validator 3 corrupt). (a)~When partial
signatures for voucher $(100, A)$ ride on precommits for block $u$, validators 0, 1, and 2 precommit $u$ in rounds 0,
2, and 4 while round 5 decides $w$ (batch $B$): the adversary combines all four shares and drains the stateless bridge
on undecided $(100, A)$. (b)~Under the decision rule with durable single-use pool consumption, zero honest shares leave
for $(100, A)$ and one post-decision message reconstructs $\sigma(100, B)$.}\label{fig:forgery}
\end{figure*}

\para{Forgery on an undecided outcome.} Apply this schedule to the four-validator treasury committee at height 100
(Figure~\ref{fig:forgery}(a)). Validators 0, 1, and 2 are honest; validator 3 is corrupt. Block $u$ realizes voucher
$(100, A)$ and conflicting block $w$ realizes $(100, B)$. Across even rounds 0, 2, and 4, validator 3 helps form a
polka of three prevotes for $u$ that reaches only one fresh honest validator before timeout: validator 0 locks and
precommits $u$ in round 0, validator 1 in round 2, and validator 2 in round 4. Across odd rounds 1, 3, and 5, polkas
for $w$ unlock validators 0 and 1 in turn; in round 5 validators 0, 1, and 3 precommit $w$, and every honest validator
decides $w$. Yet validators 0, 1, and 2 each emitted a valid partial signature on $(100, A)$ while following the
protocol. Together with validator 3's corrupt share, the adversary holds all $4 = 3f + 1$ shares of $(100, A)$,
reconstructs a complete signature $\sigma(100, A)$, and withdraws the $1{,}000$ coins for an action the chain never
decided. Replicating the three non-deciding seats into groups of $f$ validators (with one group of $f$ corrupted at the
start and zero subsequent corruptions) and keeping validator~0 as the deciding seat lifts the exact six-round trace to
every $f \ge 1$, $n = 3f + 1$, and every threshold $1 \le k \le 3f + 1$: all $3f + 1$ seats emit shares on the losing
outcome while at most $2f$ precommit it in any single round and $3f$ prevote it in round~0
(Result~\ref{res:imposs}(i), Table~\ref{tab:timing}).

\begin{table}[t]
\caption{Vote-attached versus post-decision signing ($n = 3f + 1$, $f$ corruptions). ``Undec.\ shares'': max shares
the adversary holds on a losing outcome. ``Early $\sigma$'': valid signature at live thresholds $f < k \le 2f + 1$
before any validator decides.}\label{tab:timing}
\centering\footnotesize\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}llrrl@{}}
\toprule
Signed on & Payload & \multicolumn{2}{c}{Undec.\ shares} & Early $\sigma$ \\
 & & $f{=}1$ & any $f$ & \\
\midrule
precommit & $(h, a)$ & 4 & $3f{+}1$ & yes (losing $a$) \\
prevote & $(h, r, v)$ & 3 & $3f$ & yes (losing $v$) \\
precommit & $(h, r, v)$ & 2 & $2f$ & yes ($0$ decided) \\
decision rule & $(h, a)$ & 1 & $f$ & no ($f < k \le 2f{+}1$) \\
\bottomrule
\end{tabular}
\end{table}

\para{Why round-binding falls short, and sufficiency of the decision rule.} In threshold
decryption~\cite{arlynx2026when}, binding a key to $(h, r, v)$ at threshold $k = 2f + 1$ prevents decrypting a losing
block because $f + 1$ honest locks in round $r$ prevent any conflicting block $w \ne v$ from ever deciding. For
external threshold signatures, two distinct issues remain (Table~\ref{tab:timing}, row~3). First, an external contract
verifying a treasury voucher $(h, a)$ does not know which round $r$ finalized height $h$ unless it also checks a
$(2f + 1)$-precommit commit certificate. Second, even if the external verifier accepts $(h, r, v)$ at any threshold
$k \le 2f + 1$, let $f + 1$ honest validators precommit $v$ in round~0 while timeouts delay the remaining $f$ honest
validators from precommitting: zero validators have decided any block, yet the $f + 1$ honest precommits plus $f$
corrupt shares give the adversary $2f + 1 \ge k$ valid shares and a complete external signature $\sigma(h, 0, v)$
before any decision exists on the chain (Result~\ref{res:imposs}(ii)).

Result~\ref{res:imposs} rules out precommit-attached partial signing; it does not assert that waiting for a validator's
own round-commit transition is the unique safe policy across arbitrary multi-message protocols (for example, a
validator presented with a verifiable $(2f + 1)$-precommit certificate from a single round may adopt that decision at
once). Rather, the \emph{decision rule}—emitting a partial signature for $(h, a)$ only after the validator holds a
consensus decision on a block realizing $(h, a)$—is a direct \emph{sufficient} condition that requires zero consensus
verification on the external chain and yields the tight multi-slot EUF-CMA reduction of Section~\ref{sec:security}.

\section{Erasure-free one-message lattice threshold signatures}\label{sec:lattice}

Under the decision rule, every round spent interactively signing after consensus adds post-finality latency. Standard
Fiat--Shamir lattice threshold conversions of ML-DSA~\cite{nist2024fips204} face two structural obstacles: distributed
rejection sampling aborts unless commitments are repeated or flooded, and publishing a single nonce vector
$\mathbf{w}_\pi = A\mathbf{p}_\pi + \mathbf{p}'_\pi$ before $m$ is decided lets an adversary condition the Fiat--Shamir
challenge $c = H(\dots, \mathbf{w}_\pi, m)$ on $\mathbf{w}_\pi$. We avoid both in one post-decision broadcast by
pre-dealing multi-column discrete Gaussian pools $W_\pi = [\mathbf{w}_0 \mid W_1]$ ahead of consensus and deriving a
message-bound Gaussian selector $\mathbf{u}$ \emph{without} $W_\pi$ before hashing the effective commitment
$\mathbf{w}_{\mathrm{eff}} = \mathbf{w}_0 + W_1\mathbf{u}$, while keeping external verification stateless over
$\mathbf{w}_{\mathrm{eff}}$ alone.

\para{Algebraic setup, certified CDT Gaussians, and erasure-free dealing.} Work over the power-of-two cyclotomic ring
$R_q = \mathbb{Z}_q[X]/(X^d + 1)$ with $d = 256$ and $56$-bit Proth prime
$q = 72{,}057{,}560{,}751{,}931{,}393 = 67{,}108{,}833 \cdot 2^{30} + 1$ (Proth witness $5$, $1{,}792$~bytes per packed
ring element). Because $3 \cdot 2^{30} \mid (q - 1)$, $R_q$ admits an eight-layer negacyclic NTT and multiplicative
radix-2 Shamir~\cite{shamir1979share} evaluation domains $\alpha_i = \omega^i \in \mathbb{Z}_q^\times$ up to $65{,}536$
points per coset ($16{,}384$ seats in dense \texttt{pqtr-sign}, $196{,}608$ seats across three cosets in
\texttt{pqtr-sparse}). Fix module rank $(k, \ell) = (11, 11)$, $F = [A \mid I_{11}] \in R_q^{11 \times 22}$ with $A$
expanded from a $32$-byte seed $\rho_A$, and universal BDLOP dimensions $(k_0, m_r) = (9, 31)$ ($m_r = k_0 + 2\ell$).

All short secrets and pool masks are drawn from an integer-only discrete Gaussian sampler without floating-point
arithmetic or secret-dependent branches. A base digit scans all $114$ 192-bit floor thresholds of $D_{\mathbb{Z},8}$
truncated at $114$ ($14.25\,\sigma$) with an independent sign bit ($25$~bytes per base draw); exact 320-bit rational
interval arithmetic (\texttt{pathb\_params.py}) certifies all $114$ integer floors and bounds the omitted two-sided tail
below $2.682 \times 10^{-46}$. For $t$ digits, the radix-2 convolution $\sum_{j=0}^{t-1} 2^j x_j$ achieves target
variance $V_t = 64(4^t - 1)/3$: completing the square along $(1, 2, \dots, 2^{t-1})$ leaves a kernel lattice with basis
$2e_j - e_{j+1}$ of Gram--Schmidt length at most $\sqrt{5}$, giving per-coordinate total variation distance below
$2^{-145.80}$ across up to $48$ digits.

Why the key ceremony omits per-dealer public keys (unlike ceremonies publishing per-dealer verification
shares~\cite{arlynx2026keygen}) is an exchangeability principle (\emph{Lemma~X}). When a qualified set $\mathit{Qual}$
of $m_d \ge 2f + 1$ dealers each deals degree-$f$ Shamir shares of width-$8$ Gaussian pairs
$\varphi_j = (\mathbf{s}^{(j)}, \mathbf{e}^{(j)}) \leftarrow D_{\mathbb{Z},8}^{\ell d} \times D_{\mathbb{Z},8}^{k d}$
and the committee publishes \emph{only} the aggregate key
\begin{equation}\label{eq:vk}
  \mathbf{b} = F(\mathbf{s}, \mathbf{e}) = A\mathbf{s} + \mathbf{e} \bmod q, \quad
  (\mathbf{s}, \mathbf{e}) = \sum_{j \in \mathit{Qual}} (\mathbf{s}^{(j)}, \mathbf{e}^{(j)}),
\end{equation}
the uncorrupted honest dealers' fresh contributions are exchangeable conditioned on their sum, allowing a simulator
holding $m_{\mathrm{hon}} - r$ pre-sampled draws and only the aggregate target sum $U$ of $r \ge 1$ survivors to answer
adaptive dealer corruptions on the sum-only interface with \emph{zero randomness erasure} (Result~\ref{res:lemmax}).

\para{Multi-column pools, two-stage selection, and stateless external verification.} For each pool $\pi$ (up to
$Q = 2^{32}$ unique 32-bit pool indices per epoch), each dealer $j \in \mathit{Qual}$ deals one wide base pair
$\mathbf{p}_{0,\pi}^{(j)} \in R^{22}$ at $t = 37$ digits ($\sigma_p = \sqrt{V_{37}} \approx 6.35 \times 10^{11}$) and
$\bar d = 165$ narrow pairs $P_\pi^{(j)} \in R^{22 \times 165}$ at width $\sigma_E = 8$ ($5k = 55$ uniform-block columns
plus $10k = 110$ radix-$64$ gadget columns, $64^{10} = 2^{60} > q$). Summing over $j \in \mathit{Qual}$, the committee
certifies the $166$-column syndrome header
\begin{equation}\label{eq:poolw}
  W_\pi = [\mathbf{w}_{0,\pi} \mid W_{1,\pi}] = [F\mathbf{p}_{0,\pi} \mid F P_\pi] \in R_q^{11 \times 166}
\end{equation}
before consensus, while seat $i$ stores degree-$f$ shares of the $\ell$-polynomial secret halves
$(\mathbf{p}_{0,\pi,i}, P_{\pi,i})$ without storing the $k$-polynomial error halves.

Once validators decide a block realizing message $m$ on pool $\pi$, signing proceeds through two domain-separated
hashes with exact integer cyclotomic-trace caps (using $c^*(X) = c(X^{-1})$, Parseval on $X^{256}+1$, and
Result~\ref{res:trace}):
\begin{enumerate}
\item \emph{Message-bound selector (independent of $W_\pi$).} From key digest $v = H_{\mathrm{vk}}(\mathit{vk})$, take
  the first counter $j \ge 0$ whose $20$-digit Gaussian draw $\mathbf{u} \in R^{165}$ ($\sigma_u = \sqrt{V_{20}} \approx
  4.84 \times 10^6$) from $(v, \pi, m, j)$ satisfies
  $256 \sum_{r=1}^{165} \|u_r\|_2^2 \le \tau_u = 2^{69}$, and form the effective syndrome
  $\mathbf{w}_{\mathrm{eff}} = \mathbf{w}_{0,\pi} + W_{1,\pi}\mathbf{u} \bmod q$.
\item \emph{Effective-syndrome challenge.} Take the first counter $\mathit{ctr} \ge 0$ whose seed
  $\tilde c = H_c(v, \pi, \mathbf{w}_{\mathrm{eff}}, m, \mathit{ctr})$ expands by unbiased Fisher--Yates to a weight-$\kappa$
  ($\kappa = 32$) ternary polynomial $c \in \{-1, 0, +1\}^{256}$ satisfying the 16th-moment cap
  \begin{equation}\label{eq:tracecap}
    \max_{\zeta^{256}=-1} |c(\zeta)|^{16} \le \!\!\sum_{\zeta^{256}=-1}\!\! |c(\zeta)|^{16}
    = 256\,\|(c c^*)^4\|_2^2 \le \tau^8
  \end{equation}
  at $\tau = 256$ ($\|M_c\|_2 \le 16$, where $M_c$ is negacyclic multiplication by $c$; exact 16th-moment Newton identities bound per-counter rejection below $0.3746$).
\end{enumerate}
Seat $i$ marks pool $\pi$ \texttt{Spent} in durable storage before sending and broadcasts one partial signature carrying
$\mathbf{z}_i = \mathbf{p}_{0,\pi,i} + P_{\pi,i}\mathbf{u} + c\mathbf{s}_i \bmod q$ and its BDLOP opening
$\mathbf{r}_{z,i}$ ($75{,}306$~bytes). Any $f + 1$ valid shares Lagrange-interpolate $\mathbf{z}$, recover the short
error half algebraically as
\begin{equation}\label{eq:zprime}
  \mathbf{z}' = \mathbf{w}_{\mathrm{eff}} + c\mathbf{b} - A\mathbf{z} \pmod q ,
\end{equation}
and pack $\sigma = (\pi, \mathit{ctr}, \tilde c, \mathbf{z}, \mathbf{z}')$ in $39{,}464$~bytes ($7$~bytes per signed
coefficient in $[-B_\infty, B_\infty]$, $B_\infty = 2^{52} - 1$). An external verifier holding \emph{only}
$\mathit{vk} = (\rho_A, B_2^2, \mathbf{b})$ ($19{,}760$~bytes) checks $\|(\mathbf{z}, \mathbf{z}')\|_\infty \le B_\infty$,
$\|(\mathbf{z}, \mathbf{z}')\|_2^2 \le B_2^2 = 4 \cdot 22 \cdot 256 \cdot m_d V$ ($m_d = m_{\max}$ in sparse mode; $V = V_{37} + 64(\tau_u + \tau)$),
and~\eqref{eq:tracecap}, reconstructs $\mathbf{w}' = A\mathbf{z} + \mathbf{z}' - c\mathbf{b} \bmod q$, and checks
$\tilde c = H_c(v, \pi, \mathbf{w}', m, \mathit{ctr})$—needing neither $W_\pi$ nor $\mathbf{u}$.

\para{Durable pre-sign locks and universal rank-$9$ BDLOP attribution.} Because $W_\pi$ is dealt before $m$ is chosen,
signing two messages on one pool $\pi$ risks two-challenge key exposure. When signing is triggered by the committee's
own BFT decision at height $\pi$, consensus agreement fixes one message per pool; when signing requests arrive from an
external or potentially forked log, each seat durably records at most one $\mathsf{Lock}(\pi, \mathit{seq}, d)$ and
signs only after verifying $n - f$ ($= 2f + 1$ when $n = 3f + 1$) distinct valid locks for $(\pi, \mathit{seq}, d)$, whose quorum intersection
($\ge f + 1$ seats) forces uniqueness even after $f$ adaptive corruptions (Result~\ref{res:lockfork}).

To attribute malformed shares among $2f + 1$ non-short Shamir evaluations in $O(1)$ ring operations, each seat's key
share and $166$ pool columns carry linearly homomorphic BDLOP commitments~\cite{baum2018more}
$C(\mathbf{a}; \mathbf{r}) = (B_0 \mathbf{r}, B_1 \mathbf{r} + \mathbf{a}) \bmod q$ with $B_0 \in R_q^{9 \times 31}$ and
$B_1 \in R_q^{11 \times 31}$ ($m_r = k_0 + 2\ell = 31$ leaves $\ell = 11$ excess Module-LWE secret columns beyond the
$k_0 + \ell = 20$ equations, so commitments expose zero linear forms of $\mathbf{s}_i$). Using one single-width opening per
seat and column ($\mathbf{r}_{z,i} = \mathbf{r}_{0,\pi,i} + R_{\pi,i}\mathbf{u} + c\mathbf{r}_{s,i}$, bound
$B_r^2 = 4 \cdot 31 \cdot 256 \cdot V$, materialized in-process from per-seat dealer seeds in our ceremony fixtures; Section~\ref{sec:limits}), the combiner checks $C(\mathbf{z}_i; \mathbf{r}_{z,i}) \equiv C_{0,\pi,i} +
C_{1,\pi,i}\mathbf{u} + c C_{s,i} \pmod q$, emitting standalone \texttt{ShareBlame} proofs against any invalid sender
before discarding $\mathbf{r}_{z,i}$ from $\sigma$.

\para{Anonymous cohort sortition and verifiable four-projection dealing.} While $\mathit{vk}$ and $\sigma$ are
independent of $n$, dense $2f + 1$-dealer pool ceremonies deliver $757.3$~GiB ($775{,}429.4$~MiB) per validator at $n = 100{,}000$. Because
Lemma~X requires only one uncorrupted dealer in a sum-only cohort, \texttt{pqtr-sparse} replaces all-validator dealing
by an anonymous sortition cohort: validators submit one-time WOTS+C ticket leaves to an ideal verifiable
shuffle~\cite{arlynx2026shuffle}, winning slots deal under shuffled slot identities without erasing seeds, and $2f + 1$
validators certify a rank-closed cut of $m_{\min}$ to $m_{\max}$ tickets. For any fixed corrupt set of size $f < n/3$,
$(f - i)/(n - i) < 1/3$ and $3^{81} > 2^{128}$, so the fixed-set subset-counting bound at floor $m_{\min} = 81$ leaves
all $m_{\min}$ lowest-ranked seats corrupt with probability at most $2^{-128}$ ($\mathbb{E}[M] = 390.1$, cap
$m_{\max} = 674$ at $n = 100{,}000$; Result~\ref{res:sparse}); assuming an ideal shuffle, sender-anonymous dealing
transport, and pre-vote honest ticket delivery, adaptive seat corruptions act independently of the shuffled rank order
and inherit this $1 - 2^{-128}$ survivor guarantee. Dealers
evaluate degree-$f$ polynomials across all $n \le 196{,}608$ seats via three $65{,}536$-point coset NTTs
($\omega = 26273432346128039$, shift $\gamma = 6718053092147507$), and aggregate $\mathbf{b}$ and $W_\pi$ are opened only
after summing over the qualified cut.

To prevent a corrupt dealer from injecting non-polynomial shares or oversized constants (which would split honest
interpolants or overflow $B_2$), each sparse dealer attaches a fixed-table verifiable dealing proof (\texttt{dealing.rs},
adapting Theorem~B of~\cite{arlynx2026tibe}). Across the key block ($N = 5{,}632$) or the two pool blocks ($N = 5{,}632$
base, $N = 929{,}280$ narrow), the dealer shares the concatenated secret-and-error vector $\mathbf{x} \in \mathbb{Z}_q^N$ plus $384$ Gaussian blind
coordinates $\mathbf{y}$ per block ($9$, $45$, and $11$ digits), commits all $n$ salted leaves under Merkle root $h$,
derives a $384 \times N$ centred ternary matrix $R$ from $h$, and publishes $\mathbf{v}_0 = R\mathbf{x}(0) +
\mathbf{y}(0) \bmod q$ satisfying $\|\mathbf{v}_0\|_2^2 \le B'^2 = \lfloor \frac{64}{25}\cdot 384(N V_x / 2 + V_y)\rfloor$.
Four uniform rows $D \in \mathbb{Z}_q^{4 \times 384 B_{\mathrm{blk}}}$ ($B_{\mathrm{blk}} \in \{1, 2\}$ blocks) hashed from the signed header compress each seat's stacked block checks to four
field elements $D(R\mathbf{x}_i + \mathbf{y}_i)$ ($28$~bytes packed); checking the four length-$n$ Reed--Solomon words
against constants $D\mathbf{v}_0$ via inverse coset NTTs and missing-point locators convicts degree violations with
error $q^{-4} < 2^{-223.99}$, point discrepancies with error $2^{-384}$, and constants $\|\mathbf{x}(0)\|_2 \ge
B'/\sqrt{41.80}$ with error $< 2^{-192}$ per challenge when $q \ge 40 B'/\sqrt{41.80}$ ($q/b = 89.53$ on the base block,
certified across $4{,}608$ rational intervals in Appendix~\ref{app:detect}), excluding failed dealers before opening
sums.

\section{Setup-free durable-puncture hash quorum signatures}\label{sec:hash}

Not every committee wants an interactive key-generation ceremony or structured-lattice hardness assumptions: small
custody rosters and rotating bridge committees often prefer security resting on hash functions alone, with local key
generation per validator. Replacing algebraic share aggregation by a quorum of $2f + 1$ hash-based signatures trades
$O(1)$ signature size for $O(n)$ quorum certificates; the design challenge is making each validator's key compact,
fast, self-provingly accountable on double signing, and forward-secure across roster handovers without large stateless
SPHINCS+ signatures.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=0.88cm,y=0.72cm]
  \node[font=\scriptsize\bfseries,anchor=west] at (0.0, 4.15) {Regime A: Module-LWE 1-message threshold signature};
  \node[bx] (dkg) at (1.3, 3.1) {Pre-dealt pool $\pi$\\$W=[\mathbf{w}_0\mid W_1]$\\BDLOP $C_{p,\pi,i}$};
  \node[bx] (lock) at (4.05, 3.1) {BFT decision\\plus locks on\\untrusted log};
  \node[bx] (psig) at (6.75, 3.1) {Persist \texttt{Spent}\\send $(\mathbf{z}_i, \mathbf{r}_{z,i})$\\(75,306 B)};
  \node[bx,grey] (comb) at (5.2, 1.37) {Check openings and combine $f{+}1$ shares\\$\sigma = (\pi,\mathit{ctr},\tilde{c},\mathbf{z},\mathbf{z}')$: 39,464 B};

  \draw[->] (dkg) -- (lock);
  \draw[->] (lock) -- (psig);
  \draw[->] (psig.south) -- (psig.south |- comb.north);

  \node[font=\scriptsize\bfseries,anchor=west] at (0.0, 0.35) {Regime B: Setup-free WOTS+C hash quorum signature};
  \node[bx] (epk) at (1.3, -0.7) {56 B \texttt{EpochRoot}\\GGM + Merkle\\WOTS+C leaves};
  \node[bx] (punc) at (4.05, -0.7) {BFT decision $\to$\\puncture GGM \&\\persist first};
  \node[bx,grey] (qsig) at (6.75, -0.7) {$2f{+}1$ shares\\2.6 kB ($n{=}4$)\\57.6 kB ($n{=}100$)};

  \draw[->] (epk) -- (punc);
  \draw[->] (punc) -- (qsig);
\end{tikzpicture}
\caption{The two post-quantum committee signing regimes implemented in \texttt{pqtr-sign}: Regime~A ($O(1)$ lattice
threshold aggregation from $f+1$ shares) and Regime~B (setup-free hash-only quorum signing from $2f+1$ durable-puncture
WOTS+C shares).}\label{fig:flow}
\end{figure}

\para{56-byte epoch roots and Rule~P.} In Regime~B (Figure~\ref{fig:flow}, bottom), each validator $i$ holds a single
$32$-byte master secret at the root of a puncturable Goldreich--Goldwasser--Micali (GGM) binary
tree~\cite{goldreich1986construct}. For an epoch of $S$ signing slots plus one roster-handover slot, validator $i$
derives a WOTS+C one-time key~\cite{hulsing2022sphincsc} ($24$-byte chains, Winternitz base $w \in \{16, 32, 256\}$,
fixed digit-sum checksum) at each slot leaf and publishes one $56$-byte \texttt{EpochRoot} committing
$(\mathit{chain\_id}, \mathit{epoch}, i, (w, S), \mathit{merkle\_root})$, with zero distributed key generation.

Every validator obeys \emph{Rule~P} (puncture and persist before send~\cite{arlynx2026ceremony}): upon deciding outcome $m$ at slot $s$, seat $i$
extracts slot $s$'s seed in volatile memory, punctures slot $s$'s prefix in its GGM tree (zeroizing parent nodes in
place), persists and directory-syncs the punctured state (\texttt{Durable::persist}), and emits the WOTS+C signature
only after stable storage confirms completion. Two valid WOTS+C openings at one slot on $d_1 \ne d_2$ form standalone
\texttt{DoubleSignEvidence} verified against seat $i$'s $56$-byte \texttt{EpochRoot} alone
(Result~\ref{res:puncture}(i)), and signing the epoch-close handover punctures the entire epoch subtree for
closed-epoch forward security (Result~\ref{res:puncture}(ii)).

\begin{table*}[t]
\caption{Comparison of the two post-quantum committee signing regimes across assumptions, ceremony, adaptive
erasure, and isolated Zen~5 ($4.0$~GHz) sizes and verification times ($S = 16$ epoch slots in Regime~B).}\label{tab:regimes}
\centering\footnotesize\setlength{\tabcolsep}{3.4pt}
\begin{tabular}{@{}llllrrrr@{}}
\toprule
Regime & Hardness & Setup & Adaptive dealer / & \multicolumn{2}{c}{Signature size} & \multicolumn{2}{c}{Verify time} \\
 & assumption & ceremony & seat erasure & $n{=}4$ & $n{=}2{,}000$ & $n{=}4$ & $n{=}2{,}000$ \\
\midrule
A: Module-LWE pool & MLWE ($\sigma{=}5,8$), MSIS & $(2f{+}1)$ DKG + pools & none (Lemma~X); pool spend & 39,464 B & 39,464 B & 0.584 ms & 0.587 ms \\
B: WOTS+C ($w{=}256$) & SHAKE256 / Keccak & none ($56$ B root/seat) & Rule~P GGM slot puncture & 2,606 B & 1.15 MB & 5.17 ms & 2,295 ms \\
B: WOTS+C ($w{=}16$) & SHAKE256 / Keccak & none ($56$ B root/seat) & Rule~P GGM slot puncture & 4,334 B & 1.91 MB & 0.63 ms & 278 ms \\
\bottomrule
\end{tabular}
\end{table*}

\para{Scaling crossover.} Table~\ref{tab:regimes} contrasts the two regimes across $n$. At $n = 4$ (quorum $3$) and
$n = 16$ (quorum $11$), setup-free Regime~B ($2{,}606$ and $9{,}478$~bytes at $w = 256$) is smaller than Regime~A's
constant $39{,}464$~bytes; Regime~B crosses Regime~A near $n = 67$ ($57.6$~kB at $n = 100$) and grows linearly to
$1.15$--$1.91$~MB at $n = 2{,}000$, whereas Regime~A stays $39{,}464$~bytes and verifies in $0.58$~ms at every roster
size.

\section{Consensus-coupled and classical-ROM lattice security}\label{sec:security}

\para{Reduction from multi-slot BFT signing to single-key EUF-CMA.} Consider $M$ signing slots in an adversary-scheduled
BFT system satisfying agreement and decision monotonicity, where slot $s$'s secret vector over $\mathbb{Z}_q$ is shared
by Shamir's scheme at degree $d$ ($f \le d < 3f + 1$). Under the decision rule, any undecided outcome $(s^*, m^*)$ has
zero honest shares published (\isa{decision\_rule\_undecided\_share\_bound}), confining the adversary's share reads on
$s^*$ to at most $f \le d$ uniform Shamir evaluations, while decision monotonicity (\isa{decided\_stable}) guarantees
$m^*$ was never queried to the signing oracle. Guessing $g = s^*$ yields the exact CryptHOL reduction
\begin{equation}\label{eq:eufred}
  \Adv^{\mathrm{coupled\text{-}euf}}(\mathcal{A}) = M \cdot \Adv^{\euf\text{-}\mathrm{cma}}(\mathcal{R}(\mathcal{A}))
\end{equation}
with zero adaptive-corruption loss (Result~\ref{res:eufcma}).

\para{Unconditional classical-ROM reduction on the aggregate interface.} We prove single-key unforgeability of
Regime~A in the classical random-oracle model on the \emph{aggregate signing interface} (\texttt{pathb\_proof.md}), in
which the adversary receives $\mathit{vk}$ and all pre-dealt pool headers $W_\pi$ ($Q \le 2^{32}$), makes $Q_H$ adaptive
oracle queries, and obtains at most one aggregate signature per pool under Lemma~X's sum-only dealer designation
(reserving one uncorrupted i.i.d.\ dealer contribution $X$ for the key and $(\mathbf{p}, P)$ for each pool, with known
shifts $S_x, S_0, S_1$ so $\mathbf{b} = FX + FS_x$ and $W_\pi = [F(\mathbf{p}+S_0) \mid F(P+S_1)]$). Five steps reduce
any fresh-message forgery to standard decisional Module-LWE and homogeneous systematic Module-SIS, without assuming
challenge independence from pre-published pool headers:
\begin{enumerate}
\item \emph{Master-matrix regularity (\emph{Lemma~REG}).} On $\Lambda = \ker_q F \subset \mathbb{Z}^{5632}$, a nonzero
  dual vector shorter than $B/q$ ($B = 2^{26}$) yields a nonzero residue $\mathbf{r} \in R_q^{11}$ with
  $\|\mathbf{r}\|_\infty, \|A^\top \mathbf{r}\|_\infty < B$. By cyclotomic irreducibility, Parseval, and AM--GM, $q$
  divides any nonzero component's multiplication resultant to the multiplicity of $\mathbf{r}$'s common NTT zeros,
  bounding common zeros by $137$ ($m \ge 119$ live slots) and the union bound over uniform $A$ by
  $\sum_{m=119}^{256}\binom{256}{m}(2B-1)^{22m} q^{-11m} < 2^{-2367} < 2^{-200}$. Outside this event, dual coordinate
  tails and Poisson summation establish $\eta_{2^{-256}}(\Lambda) \le s = 2^{32}$ in $\sigma$-units, making every
  syndrome of a Gaussian with covariance $\succeq s^2 I$ flat within $(1\pm 2^{-256})/(1\mp 2^{-256})$.
\item \emph{Noisy linear-observation splitting.} Given width-$8$ secret coordinates $X$ and a noisy linear observation
  $H = M X + E$ of noise variance $p^2$, the conditional precision $P_* = \frac{1}{64}I + M^\top M / p^2$ satisfies
  $P_*^{-1} \succeq 58.51\,I$ for the pool selector observation ($\|M\|_2^2 \le \tau_u = 2^{69}, p^2 = V_{37}$) and
  $P_*^{-1} \succeq 51.20\,I$ for $Q = 2^{32}$ stacked key observations ($p^2 = \sigma_y^2 = 2^{40}$). Both exceed
  $2 \cdot 5^2 = 50$, leaving inner residual covariance $25I - 625 P_* \succeq 12\,I$ and splitting off standard
  width-$5$ Module-LWE syndromes within $< 2^{-255}$ statistical error.
\item \emph{Per-pool radix-$64$ gadget steering.} Pre-initializing selector and challenge tapes on first touch (including
  exact conditional 200-bit digit-tape inversion), we guess pool $\pi$'s opened candidate $j^*$ (or none), pre-sample
  $\mathbf{u}^*$ independently (valid because $W_\pi$ is excluded from the selector hash), switch $U = FP$ to uniform
  via $165$ width-$5$ MLWE hybrids while retaining $\mathbf{h} = \mathbf{p} + P\mathbf{u}^*$, sample fresh
  $(\tilde{\mathbf{p}}, \tilde P)$ to shift $U' = U - F\tilde P$, and
  replace $U'$ by the Micciancio--Peikert~\cite{mp12} trapdoor matrix $D' = [\bar A \mid G - \bar A T]$ ($5$ uniform
  $11$-column blocks in $\bar A$, $G = I_{11} \otimes (1, 64, \dots, 64^9)$, $T \in R^{55 \times 110}$ of width $8$) via
  $110$ width-$8$ MLWE switches (4-block pivot failure $\le (256/(q-1))^4 < 2^{-191.99}$; subgaussian tail
  $\Pr[\|T\|_2 > 15{,}360] \ll 2^{-256}$). Because $\sigma_u = \sqrt{V_{20}} > 4\sqrt{(1 + 15{,}360^2)(1 + 64^2)}$,
  nearest-plane preimage sampling steers every candidate's selector to $D'\mathbf{u}_j = F(\mathbf{p}_j + S_0) -
  \mathbf{w}_0$ for uniform $\mathbf{w}_0$ and fresh width-$\sigma_p$ masks $\mathbf{p}_j$ via Lemma~REG (incurring
  guessing factor $Q_H + Q$ under predetermined per-pool query budgets $\sum_\pi J_\pi \le Q_H$, or $Q(Q_H + 1)$ under a
  global cap alone).
\item \emph{Commit--Select--Respond (\emph{Lemma~CSR}) and key switch.} With $\sigma_y = 2^{20}$ and
  $\delta_y = 16/\sigma_y^2$, our parameters satisfy $V_{37} \ge \tau \sigma_y^2 / (1 - \delta_y) + s^2$
  ($4.03 \times 10^{23} > 1.84 \times 10^{19}$). Decomposing each candidate's wide mask as $\mathbf{m} = c\mathbf{y} +
  \mathbf{g}$ with $\mathrm{Cov}(\mathbf{g}) = V_{37}I - \sigma_y^2 M_c M_c^\top \succeq s^2 I$~\cite{hwang2026proving},
  every unopened candidate's syndrome $F\mathbf{g}$ is flat by Lemma~REG uniformly in $\mathbf{y}$, allowing one shared
  $\mathbf{y}_\pi$ per pool even under adaptive opening selection; stacked width-$5$ MLWE splitting then replaces
  $\mathbf{b}_0 = FX$ by uniform across all $Q \le 2^{32}$ pools.
\item \emph{Forking and BDLOP binding.} Guessing the first touch of the forged fresh message ($\le Q_H + 1$) and forking
  at $H_c$ yields two challenges $c_1 \ne c_2$ at one $(\mathbf{w}', m^*, \mathit{ctr}^*)$, producing a nonzero
  homogeneous systematic Module-SIS vector $[A \mid I_{11} \mid -\mathbf{b}](\Delta\mathbf{z}, \Delta\mathbf{z}',
  \Delta c)^\top \equiv \mathbf{0} \pmod q$ of Euclidean norm at most $2\sqrt{B_2^2 + 32}$. Independently, two accepted
  openings of a BDLOP anchor to distinct shares yield a nonzero kernel vector of $B_0 \in R_q^{9 \times 31}$ of norm at
  most $2 B_r$.
\end{enumerate}

\para{Concrete Core-SVP security and remaining simulation boundary.} Evaluating primal uSVP and $q$-ary Module-SIS under
the geometric series assumption ($0.292\,\beta$ classical, $0.265\,\beta$ quantum~\cite{albrecht2015concrete};
\texttt{coresvp.py}) confirms $> 143$-bit quantum Core-SVP margins across every evaluated instance (dense $n \le 2{,}000$
and sparse $n \le 100{,}000$): width-$5$ Module-LWE
gives $\beta = 540$ ($157.7$c / $143.1$q bits) and width-$8$ gadget Module-LWE gives $\beta = 560$
($163.5$c / $148.4$q); Module-SIS forgery gives $\beta = 750$ ($219.0$c / $198.8$q) at $n = 4$, $\beta = 656$
($191.6$c / $173.8$q) at $n = 100$, $\beta = 597$ ($174.3$c / $158.2$q) at the $674$-dealer sparse cap, and
$\beta = 582$ ($169.9$c / $154.2$q) at $n = 2{,}000$; and universal $(9, 31)$ BDLOP share-attribution binding gives
$\beta = 579$ ($169.1$c / $153.4$q) at every committee size.

Two explicit boundaries separate the CryptHOL theorem~\eqref{eq:eufred} from this aggregate reduction. First,
published per-seat BDLOP anchors $(C_{s,i}, C_{p,\pi,i})$, partial openings $\mathbf{r}_{z,i}$, and per-dealer sparse
norm projections $\mathbf{v}_0$ expose linear observations beyond Lemma~X's sum-only hypothesis; jointly simulating
those observations under adaptive threshold corruptions (and proving QROM multi-forking extraction) remains open.
Second, Regime~B relies solely on SHAKE256/Keccak PRF and second-preimage resistance ($192$-bit classical / $96$-bit
Grover margins on $24$-byte chains).

\section{Formal results}\label{sec:proved}

Results~\ref{res:imposs} to~\ref{res:puncture} are machine-checked in Isabelle2026/HOL with
CryptHOL~\cite{basin2020crypthol} in session \isa{Threshold\_Signing} (theory \isa{Threshold\_Signing.thy}), building
on \isa{Consensus\_Coupling}. Result~\ref{res:sparse} is machine-checked in Lean~4 (module
\texttt{PanZk.Bushel.SparseDealing}, without \texttt{sorry}; each theorem depends only on Lean's three standard axioms).
Appendix~\ref{app:statements} gives full theorem statements, and Table~\ref{tab:status} summarizes verification scope.

\begin{res}[vote-attached signing impossibility]\label{res:imposs}
(i)~For every $f \ge 1$, $n = 3f + 1$, and every $(k, n)$-threshold signature scheme ($1 \le k \le 3f + 1$) composed
with Tendermint under strict timeout guards, attaching partial signatures of an un-rounded external outcome $a$ to
non-nil precommits reaches in six rounds (under static initial corruption of $f$ validators) a state where validator~0
is honest and has decided $w$, no validator ever decides $u \ne w$ in that state or any later reachable state, at most
$2f$ seats precommitted $u$ in any single round, $3f$ seats prevoted $u$ in round~$0$, and the adversary holds valid partial signatures on $a_u$ from all
$3f + 1$ seats and reconstructs a signature $\sigma(a_u)$ accepted by $\mathit{vk}$
(\isa{precommit\_signing\_forges\_undecided\_all\_f}; $f = 1$ corollary \isa{precommit\_signing\_forges\_undecided}).
(ii)~For every $f \ge 1$, $n = 3f + 1$, and $1 \le k \le 2f + 1$ under strict guards, even when partial signatures bind
$(r, v)$, there is a reachable state with $f$ corrupt validators in which zero validators have decided any block, yet
the adversary holds $2f + 1 \ge k$ valid partial signatures for $(0, v)$ and reconstructs an externally valid signature
(\isa{round\_bound\_precommit\_signs\_before\_decision}).
\rpart{Assumes.} Tendermint's strict transition system (\isa{Tendermint\_Model}) and reconstruction completeness on any
$k$ distinct valid shares.
\rpart{Scope.} Precommit-attached signing without consensus-certificate verification on the external chain.
\end{res}

\begin{res}[consensus-coupled multi-slot EUF-CMA]\label{res:eufcma}
Let $n = 3f + 1$ validators run any BFT transition system satisfying agreement, decision stability, and the decision
rule across $M$ distinct signing slots, with each slot's secret vector over a finite field $\mathbb{F}$ shared via
degree-$d$ Shamir sharing ($f \le d < 3f + 1$). In every reachable state, any undecided outcome $(s, m^*)$ has zero
honest shares published and at most $f$ exposed shares (\isa{decision\_rule\_undecided\_share\_bound}); and for every
coupled adversary $\mathcal{A}$ there is an explicit single-key adversary $\mathcal{R}(\mathcal{A})$ with
$\Adv^{\mathrm{coupled\text{-}euf}}(\mathcal{A}) = M \cdot \Adv^{\euf\text{-}\mathrm{cma}}(\mathcal{R}(\mathcal{A}))$
(\isa{decision\_rule\_threshold\_euf\_cma}).
\rpart{Assumes.} Ideal per-slot key and Shamir share generation over $\mathbb{F}$ with $3f + 1$ distinct nonzero
evaluation points, lossless key generation, and an adversary-scheduled BFT execution with at most $f$ adaptive
corruptions.
\rpart{Scope.} Reduction over an ideal Shamir functionality; Section~\ref{sec:security} separately treats the aggregate
lattice reduction, BDLOP binding, and the open joint per-seat simulation.
\end{res}

\begin{res}[durable pre-sign lock fork prevention]\label{res:lockfork}
In any asynchronous forked-board execution over $n \ge 3f + 1$ seats with at most $f$ adaptive corruptions in which
still-honest seats durably record at most one lock digest per pool $\pi$ and emit a partial signature on $(\pi, d)$
only after $n - f$ seats have locked $(\pi, d)$, any two $(n - f)$ lock quorums on pool $\pi$ name the same digest
(\isa{lock\_quorums\_unique\_digest}), and across all reachable earlier and later states at most one message digest
ever obtains an honest partial signature on pool $\pi$ (\isa{lock\_prevents\_two\_challenge\_pool\_fork}).
\rpart{Assumes.} Monotonicity of corruptions, emitted locks, and partial signatures; state-local single-lock
persistence for uncorrupted seats; $3f + 1 \le n$ and $|C| \le f$.
\rpart{Scope.} Safety against forked-log nonce reuse; lock delivery liveness depends on transport.
\end{res}

\begin{res}[erasure-free lazy designation, Lemma~X]\label{res:lemmax}
Let $m$ honestly dealt qualified dealers draw i.i.d.\ fresh secrets $\varphi \leftarrow \Phi^m$ over any abelian group
(finite or countably infinite, including discrete Gaussians over $\mathbb{Z}^d$), with no erasure. For every $1 \le r
\le m$ and every adaptive CryptHOL adversary $\mathcal{A}$ that receives the public aggregate $S = \sum_{j < m}
\varphi_j$ and adaptively corrupts up to $m - r$ distinct dealers, $\mathcal{A}$'s output distribution is identical to
that produced by a simulator holding $m - r$ independent samples $v \leftarrow \Phi^{m-r}$ and only the aggregate sum
$U$ of $r$ uncorrupted draws, answering the $k$-th adaptive corruption with $v_k$ (\isa{lemma\_x\_signing\_sim}).
\rpart{Assumes.} Countable sub-probability distribution $\Phi$ over an abelian group and transcript dependence on
honest fresh parts solely through their sum $S$.
\rpart{Scope.} Sum-only dealer interface; individual per-seat anchors and per-dealer norm vectors lie outside this
experiment.
\end{res}

\begin{res}[cyclotomic trace spectral bound]\label{res:trace}
For any list of nonnegative real root norms $x_0, \dots, x_{d-1} \ge 0$, positive exponent $k > 0$, and cap $B \ge 0$,
$\sum_{j < d} x_j^k \le B^k$ implies $x_i \le B$ for every $i < d$ (\isa{trace\_pow\_bounds\_max\_sq}).
\rpart{Assumes.} Real nonnegativity of $x_j$ at the $d$ roots of $X^d + 1 = 0$.
\rpart{Scope.} Root-power positivity inequality; Parseval trace identities for $\mathbf{u}$ ($k = 1$) and $c$ ($k = 8$)
are established in Section~\ref{sec:lattice}.
\end{res}

\begin{res}[durable-puncture accountability and closed epochs]\label{res:puncture}
Under Rule~P, (i)~any seat producing two valid one-time signatures on distinct digests at the same epoch and slot is
necessarily corrupt (\isa{durable\_puncture\_no\_double\_sign}), and (ii)~closing an epoch leaves zero signing leaves
of that epoch held in the seat's state (\isa{closed\_epoch\_erases\_unused\_slots}).
\rpart{Assumes.} Locale \isa{durable\_puncture\_quorum}, instantiated by \isa{durable\_puncture\_quorum\_instance}.
\rpart{Scope.} State-machine accountability and erasure under standard SHAKE256 hash assumptions.
\end{res}

\begin{res}[sparse cohort dealing]\label{res:sparse}
(i)~Over every commutative ring, for every $k$ and every $\omega$ with $\omega^{2^{k-1}} = -1$, the iterative
bit-reversed radix-2 transform of coefficients $c_0, \dots, c_{2^k - 1}$ returns $\sum_j c_j (\omega^i)^j$ at every
index $i < 2^k$ (\lean{iterative\_fft\_eq\_shamir\_eval}), and the transform of $c_j \gamma^j$ returns the values at
$\gamma\omega^i$ (\lean{coset\_ntt\_eval\_eq\_shamir\_eval}); $\mathbb{Z}_{72057560751931393}$ has such an $\omega$ for
$k = 16$ (\lean{omega65536\_isRadix2Root}), shift order $196{,}608$ (\lean{pathB\_shift\_order\_witness}), and
$2^{192} < q^4$ (\lean{pathB\_projection\_count}).
(ii)~For $m$ i.i.d.\ rational-weighted draws on a commutative ring, any two uncorrupted dealers have the same
conditional distribution given the public sum $S$ and revealed corruptions (\lean{sparse\_sum\_exchangeable}), and one
survivor uniquely absorbs $S$ (\lean{lazy\_designation\_survivor\_absorbs}).
(iii)~For all $3f < n$ and $81 \le m \le n$, $2^{128}\binom{f}{m} \le \binom{n}{m}$
(\lean{anonymous\_sortition\_128bit\_survivor\_bound}); any $> f$-voted cut where honest voters enforce downward rank
closure contains every universally seen lower-ranked ticket (\lean{certified\_cut\_rank\_closed}) and an honest survivor
(\lean{rank\_closed\_cut\_128bit\_survivor}); and at $n = 100{,}000$ all three binomial tails ($> 674$ winners, $< 81$
honest winners, and $\ge 1{,}389$ fallback corrupt winners) are bounded by $2^{-128}$
(\lean{witness\_dealer\_cap\_tail\_100k\_128bit}, \lean{witness\_honest\_floor\_tail\_100k\_128bit},
\lean{witness\_censored\_leader\_corrupt\_tail\_100k\_128bit}).
\rpart{Assumes.} Fixed cohort size in (ii); $f < n/3$, distinct ranks, and pre-vote honest ticket delivery in (iii).
\rpart{Scope.} Lean~4 mechanizes the coset NTT, field/projection arithmetic witnesses, fixed-size exchangeability,
survivor bound, cut closure, and $n = 100{,}000$ binomial tails; ideal shuffle uniformity and fixed-table four-projection
soundness (Appendix~\ref{app:detect}) are proved on paper.
\end{res}

\begin{table}[t]
\caption{Verification status of claims. ``Mechanized'': Isabelle/HOL (\isa{Threshold\_Signing}). ``Lean~4'':
\texttt{PanZk.Bushel.SparseDealing}.}\label{tab:status}
\centering\footnotesize\setlength{\tabcolsep}{1.6pt}
\begin{tabular}{@{}lll@{}}
\toprule
Claim & Status & Where \\
\midrule
6-round forgery ($\forall f,\ k \le 3f{+}1$) & Mechanized & Result~\ref{res:imposs}(i) \\
Pre-decision $\sigma$ ($\forall f,\ k \le 2f{+}1$) & Mechanized & Result~\ref{res:imposs}(ii) \\
Multi-slot BFT $\to$ EUF-CMA & Mechanized & Result~\ref{res:eufcma} \\
$n-f$ \texttt{Lock} fork guard & Mechanized & Result~\ref{res:lockfork} \\
Lemma~X dealer simulation & Mechanized & Result~\ref{res:lemmax} \\
Trace power root bound & Mechanized & Result~\ref{res:trace} \\
Rule~P blame \& closed epochs & Mechanized & Result~\ref{res:puncture} \\
Locale instances (all 4) & Mechanized & \texttt{Threshold\_Signing} \\
Coset NTT \& 56-bit field & Lean~4 & Result~\ref{res:sparse}(i) \\
Exchangeability given sum & Lean~4 & Result~\ref{res:sparse}(ii) \\
$2^{-128}$ survivor, cut \& tails & Lean~4 & Result~\ref{res:sparse}(iii) \\
Aggregate ROM MLWE/MSIS & Paper proof & Section~\ref{sec:security} \\
4-proj.\ audit \& CDT bounds & Paper + script & Sec.~\ref{sec:lattice}, App.~\ref{app:detect} \\
Core-SVP ($\ge 143.1$q bits) & Estimate & Section~\ref{sec:security} \\
\bottomrule
\end{tabular}
\end{table}

\para{Specification and implementation conformance.} Four concrete interfaces connect \isa{Threshold\_Signing.thy} and
\texttt{PanZk.Bushel.SparseDealing} to \texttt{crates/pqtr-sign} and \texttt{crates/pqtr-sparse}: (i)~the Rust test
suite replays \texttt{pqtr-bft}'s signed six-round Tendermint execution at $n = 4$ under both
\texttt{UnsafePrecommitSigningApp} and \texttt{DecisionSigningApp}; (ii)~\texttt{SeatSigner} and
\texttt{EpochSeatSigner} persist pool consumption and GGM punctures via \texttt{Durable::persist} across every crash
point (\texttt{every\_crash\_point}); (iii)~the selector's $42{,}240$-coordinate ($844{,}800$-digit) CDT stream is cross-checked against an
independent Python SHAKE256 tape (\texttt{selector\_\allowbreak{}matches\_\allowbreak{}independent\_\allowbreak{}integer\_\allowbreak{}tape}); and (iv)~an eight-point NTT
known-answer vector is shared between Rust and Lean, while an adversarial test reseals a corrupted final narrow column
with a valid Merkle path and verifies that the four-word projection audit excludes the dealer and reconstructs a valid
signature from the survivors.

\section{Evaluation and related work}\label{sec:eval}

\para{Measured single-core cost.} Table~\ref{tab:bench} reports single-core release-build measurements
(\texttt{crates/pqtr-sign/research/bench.out}) pinned to an isolated AMD Zen~5 core at a fixed $4{,}000$~MHz
(\texttt{isolcpus}, \texttt{nohz\_full}, sibling thread idle). In Regime~A, $\mathit{vk}$ is $19{,}760$~bytes, a dense
partial signature with its rank-$9$ BDLOP opening is $75{,}306$~bytes, and the combined signature is $39{,}464$~bytes at
every committee size. Key generation takes $14.18$~ms ($n = 4$) to $293.71$~ms ($n = 100$) and $166$-column pool dealing
takes $2.30$~s ($n = 4$) to $54.79$~s ($n = 100$). Post-decision signing takes $139.7$--$140.2$~ms (dominated by
sampling the $165$-column $20$-digit Gaussian selector), combining $f + 1$ shares with BDLOP checks takes $141.1$~ms
($n = 4$) to $494.5$~ms ($n = 100$; pure $667$-share Lagrange interpolation over $R_q^{11}$ at $n = 2{,}000$ takes
$3.84$~ms), and standalone external verification takes $0.578$--$0.587$~ms across all roster sizes. In Regime~B, each
seat's \texttt{EpochRoot} is $56$~bytes; quorum signatures scale from $2{,}606$~bytes ($5.17$~ms verify at $w = 256$) or
$4{,}334$~bytes ($0.63$~ms at $w = 16$) at $n = 4$ to $57.6$~kB ($115.3$~ms) at $n = 100$ and $1.15$~MB ($2.29$~s) at
$n = 2{,}000$.

\begin{table*}[t]
\caption{Isolated-core measurements of \texttt{pqtr-sign} on AMD Zen~5 pinned at $4{,}000$~MHz
(\texttt{crates/pqtr-sign/research/bench.out}). Regime~A combines $k = f + 1$ shares ($|\mathit{vk}| = 19{,}760$~B,
$|\sigma_i| = 75{,}306$~B at universal $(k_0, m_r) = (9, 31)$); Regime~B aggregates $2f + 1$ WOTS+C shares ($S = 16$
slots, $56$~B \texttt{EpochRoot}/seat). At $n = 2{,}000$, Regime~A ``Combine'' measures $667$-share Lagrange
interpolation over $R_q^{11}$.}\label{tab:bench}
\centering\small
\begin{tabular}{@{}rrrrrrrrr@{}}
\toprule
$n$ & $f$ & \multicolumn{4}{c}{Regime A (Module-LWE 1-message pool)} & \multicolumn{3}{c}{Regime B (WOTS+C $w{=}256$ quorum)} \\
\cmidrule(lr){3-6}\cmidrule(lr){7-9}
 & & $|\sigma|$ (B) & Sign (1 seat) & Combine & Verify & $|\sigma|$ (B) & Roster $\mathit{vk}$ (B) & Verify \\
\midrule
4 & 1 & 39,464 & 140.2 ms & 141.1 ms & 0.584 ms & 2,606 & 224 & 5.169 ms \\
16 & 5 & 39,464 & 139.7 ms & 185.3 ms & 0.578 ms & 9,478 & 896 & 19.101 ms \\
100 & 33 & 39,464 & 139.7 ms & 494.5 ms & 0.580 ms & 57,582 & 5,600 & 115.332 ms \\
2,000 & 666 & 39,464 & --- & 3.84 ms & 0.587 ms & 1,145,076 & 112,000 & 2,294.561 ms \\
\bottomrule
\end{tabular}
\end{table*}

\para{Sparse dealing at scale.} Table~\ref{tab:sparse} reports \texttt{crates/pqtr-sparse} from $n = 2{,}000$ to
$n = 100{,}000$ on the same $4{,}000$~MHz isolated Zen~5 core (\texttt{crates/pqtr-sparse/research/bench.out}). One
degree-$33{,}333$ polynomial evaluates across all $100{,}000$ seats in $1.2045$~ms (two $65{,}536$-point coset NTTs vs.\
$20.20$~s extrapolated Horner, a $16{,}773\times$ speedup), and $33{,}334$-point subproduct-tree Lagrange weights take $195.61$~ms.
At $n = 100{,}000$, each $166$-column pool dealer header (ticket, Merkle root, and two $384$-row norm vectors) is
$7{,}212$~bytes and each private seat envelope ($166 \cdot 22$ ring elements at $1{,}792$~B, $768$ blinds, $32$-byte
seed, $548$-byte path) is $6{,}550{,}340$~bytes ($6.25$~MiB), plus $3.12$~MiB common $(W_\pi, \text{root})$: across the
expected $390.1$-dealer cohort, per-validator dealing payload drops from $757.26$~GiB ($775{,}429.37$~MiB; dense $2f + 1$
dealers plus full anchor directory) to $2.39$~GiB ($2{,}442.42$~MiB; $4.12$~GiB at the $674$-dealer cap)—a $317.5\times$ reduction
(excluding $2.80$~MB/dealer of $28$-byte projected-word reports and directory/cut transport). End-to-end $2^{-40}$-sized
ceremonies at $n = 16$ ($16$ key / $15$ pool dealers, full table audit included) run in $343.1$~ms (key) and $53.57$~s
(pool), signing in $140.9$~ms into an unmodified $39{,}464$-byte signature. Carrying full $166$-column Merkle anchor
leaves in every sparse partial signature costs $6.06$~MB/share ($202.1$~GB across $33{,}334$ shares), whereas optimistic
fault-free aggregation interpolates $33{,}334$ bare $\mathbf{z}_i$ shares ($19{,}712$~B each, $657$~MB total) and checks
$A\mathbf{z} + \mathbf{z}' \equiv \mathbf{w}_{\mathrm{eff}} + c\mathbf{b}$ in $0.58$~ms, requesting BDLOP anchor leaves
only on fallback blame.

\begin{table}[t]
\caption{Sparse dealing of one $166$-column Regime~A pool ($4{,}000$~MHz isolated Zen~5; byte totals from exact packed
wire encodings, excluding $28$~B/seat projection reports and cut/directory transport).}\label{tab:sparse}
\centering\footnotesize\setlength{\tabcolsep}{2.6pt}
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$n$ & $m_{\min}$ & $\mathbb{E}[M]$ & Transform & Lagrange & Sparse & Dense \\
 & & & (ms) & (ms) & (MiB) & (MiB) \\
\midrule
2,000 & 78 & 357.9 & --- & --- & 2,241.2 & 15,510.6 \\
4,096 & 80 & 375.4 & 0.0220 & 3.27 & 2,350.7 & 31,765.6 \\
16,384 & 81 & 387.4 & 0.1144 & 17.35 & 2,425.5 & 127,049.8 \\
65,536 & 81 & 389.8 & 0.5808 & 92.58 & 2,440.7 & 508,186.8 \\
100,000 & 81 & 390.1 & 1.2045 & 195.61 & 2,442.4 & 775,429.4 \\
\bottomrule
\end{tabular}
\end{table}

\para{Use in custody.} Both regimes instantiate the threshold authorization predicate of a multi-chain custody state
machine (\texttt{PanZk.Bushel.WalletAuthority}, outside this paper's archive), whose Lean~4 model verifies per-window
asset outflow caps (\lean{wallet\_vault\_safe}) and bounded-delay cold/guardian recovery (\lean{wallet\_vault\_live}).

\para{Related work.}
\emph{Lattice threshold signatures.} Ringtail~\cite{boschini2024ringtail} uses a multi-column nonce matrix in two online
rounds for static corruptions where the first-round oracle knows the signing set; Regime~A deals $166$-column discrete
Gaussian pools ahead of consensus, hashes the message-bound selector without $W_\pi$ so one post-decision broadcast
suffices without knowing the signing coalition, proves unconditional aggregate-interface classical-ROM security via
Micciancio--Peikert radix-$64$ trapdoors~\cite{mp12} and Hint-MLWE Gaussian splitting~\cite{kim2023toward,hwang2026proving}
without shared NTRU/GPV trapdoors~\cite{bendlin2013share,espitau2024flood,delpino2024threshold}, and adds
rank-$9$ BDLOP blame (with full per-seat adaptive threshold simulation left open; Section~\ref{sec:limits}). For stock FIPS~204 / Falcon verifiers, Quorus~2.0~\cite{bienstock2026quorus} ($15$ online MPC
rounds), Triptych~\cite{li2026triptych}, ML-DSaaS~\cite{rambaud2026mldsaas} (requiring a client signature and central
relayer salt), and Peregrine~\cite{garg2026peregrine} ($13$ rounds) trade online rounds or relayer assumptions for
standard verification keys, whereas TSitH~\cite{feneuil2026tsith} and Every Draw Counts~\cite{wuyunsiqin2026every}
target $O(n)$ symmetric/multisignature settings (such as weighted rosters~\cite{kniep2026alpenglow}) without modelling
multi-round BFT lock overrides.

\emph{Sortition and consensus timing.} Cryptographic sortition~\cite{gilad2017algorand} and YOSO
committees~\cite{gentry2021yoso,benhamouda2020can} motivate our shuffled one-time ticket board, which combines sum-only
dealing (zero secret erasure) with a rank-closed cut and a four-projection dealing audit. Xiang et
al.~\cite{xiang2024latency}, Boneh et al.~\cite{boneh2025context}, Arlynx~\cite{arlynx2026when}, and Lie and
Marsh~\cite{lie2026finality} study consensus-coupled decryption and finality disclosure; Result~\ref{res:imposs}
establishes the stricter lower bound faced by stateless external signature verifiers even under round-bound precommits.

\section{Limitations}\label{sec:limits}

\para{Custom verifier format and pool inventory.} Regime~A's $19{,}760$-byte key and $39{,}464$-byte signature verify a
Module-LWE relation ($0.58$~ms native CPU) rather than FIPS~204 ML-DSA, and consume one pre-dealt $166$-column pool per
signed decision (up to $2^{32}$ pools per epoch key; Regime~B fixes slot capacity $S$ per $56$-byte \texttt{EpochRoot}).
At Shamir degree $f$, $f + 1$ colluding validators can sign off-chain, and single-use pool/leaf state requires
rollback-resistant \texttt{Durable} storage.

\para{Aggregate versus full adaptive threshold simulation.} CryptHOL mechanizes the universal-$f$ timing lower bounds,
ideal-Shamir multi-slot EUF-CMA reduction, durable locks, Lemma~X, trace bounds, and Rule~P, while Lean~4 mechanizes
the coset NTT, field witnesses, fixed-cohort exchangeability, and $2^{-128}$ sortition/binomial tails. Our paper
reduction from aggregate-interface forgery to width-$5$/$8$ Module-LWE and Module-SIS does not simulate the extra
per-seat BDLOP anchors $(C_{s,i}, C_{p,\pi,i})$, partial openings $\mathbf{r}_{z,i}$, and per-dealer sparse norm vectors
$\mathbf{v}_0$ under adaptive threshold corruptions, nor QROM multi-forking extraction (Table~\ref{tab:status}).

\para{Fixed-table sparse audit and network transport.} The four-projection sparse dealing check assumes a fixed
complete receiver table (recomputed in-process in the prototype; selecting an accepting subset after seeing $D$ would
require $2{,}545$ masked combinations, adding $594.8$~MB per header). A distributed deployment requires private
sender-anonymous envelope transport, an ideal ticket shuffle, pre-vote ticket dissemination (without which the
$n = 100{,}000$ floor rises to $1{,}389$ and traffic to $17.64$~GiB), authenticated computation of each seat's
$28$-byte projection report, and consensus on dealer exclusions; coordinated malicious constants below the audit
detection threshold $b = B'/\sqrt{41.80}$ ($\sqrt{41.80} \approx 6.47\times$ below $B'$, or $16.9\times$ the honest
base-column RMS norm) can still cause an aggregate norm abort. Moreover, our prototype ceremonies materialize
single-opening per-seat BDLOP directories (and basis syndrome openings) in-process; a decentralized ceremony without a
seat-anchor consistency proof that instead sums $m_d$ per-dealer BDLOP openings scales $B_r^2$ by $m_d$
($\beta = 553$--$433$, $146.5$--$114.7$q bits at $(9, 31)$ across $m_d = 3$--$1{,}333$, or $\ge 151.8$q bits at
$(11, 33)$).

\para{Acknowledgments.} We thank the anonymous Hexagon referee for detailed and constructive feedback on an earlier
version of this paper.

\para{Reproducibility and AI disclosure.} All Rust crates (\texttt{crates/pqtr-sign}, \texttt{crates/pqtr-sparse}),
Isabelle2026/CryptHOL theories (\texttt{Threshold\_Signing.thy}), Lean~4 proofs (\texttt{SparseDealing.lean}), rational
CDT/detection/Core-SVP check scripts, and isolated-core benchmark logs (\texttt{docs/threshold-signing-checks/}) are
included in the companion archive. Under the IACR Policy on AI-Assisted Contributions, this paper, its formalizations,
and its implementation are disclosed as \emph{Predominantly AI-generated work}, formulated, directed, and audited by
Ember Arlynx.

\bibliographystyle{abbrvunsrt}
\bibliography{refs}

\clearpage
\appendix
\section{Full statements}\label{app:statements}

This appendix states every machine-checked result of session \isa{Threshold\_Signing} (theory
\isa{Threshold\_Signing.thy}, building on \isa{Consensus\_Coupling} and \isa{Threshold\_MLKEM\_Release}) in full,
together with its locale assumptions and non-vacuity instances, and then the Lean~4 statements of
Result~\ref{res:sparse}.

\subsection{Vote-attached timing impossibility}

Locale \isa{threshold\_sig\_scheme} fixes seat count $n$, threshold $k$ ($1 \le k \le n$), lossless key generation
\isa{ts\_keygen} outputting $(\mathit{vk}, \mathit{sk}, \mathit{shs})$ with $|\mathit{shs}| = n$, partial signer
\isa{ts\_part}, combiner \isa{ts\_combine}, and external verifier \isa{ts\_verify}, assuming reconstruction
completeness: for any distinct list $\mathit{js} \subseteq \{0, \dots, n-1\}$ of length at least $k$, combining
$\{(j, \isa{ts\_part}\ (\mathit{shs}!j)\ m)\}_{j \in \mathit{js}}$ returns $\mathrm{Some}\ \sigma$ with
$\isa{ts\_verify}\ \mathit{vk}\ m\ \sigma = \mathrm{True}$.

\begin{athm}[\isa{precommit\_signing\_forges\_undecided\_all\_f}, \isa{precommit\_signing\_forges\_undecided}]\label{thm:precommitforge}
In \isa{threshold\_sig\_scheme} with $n = 3f + 1$, any $f \ge 1$, and any $1 \le k \le 3f + 1$, let
$(\mathit{vk}, \mathit{sk}, \mathit{shs}) \in \mathrm{set\_spmf}\ \isa{ts\_keygen}$ and let
$\mathit{realize} : \mathrm{bool} \to \text{'msg}$ satisfy $\mathit{realize}\ \mathrm{False} \ne
\mathit{realize}\ \mathrm{True}$. There exist an event trace $\mathit{es} = \mathrm{map}\ \isa{Corrupt}\ Z \mathbin{@}
\mathit{rest}$ (with zero corruptions in $\mathit{rest}$), a state $\mathit{st}$ reached in six rounds from \isa{tinit}
under \isa{tstep f True}, $\mathit{js} = [0, \dots, n - 1]$, and a signature $\sigma$ such that:
(i)~$|\isa{corr}\ \mathit{st}| = f$, $0 \notin \isa{corr}\ \mathit{st}$, and
$\isa{dec}\ (\isa{ps}\ \mathit{st}\ 0) = \mathrm{Some}\ (5, \mathrm{True})$;
(ii)~for every state $\mathit{st}'$ later than $\mathit{st}$ under \isa{tstep f False}, no validator $q$ ever has
$\isa{dec}\ (\isa{ps}\ \mathit{st}'\ q) = \mathrm{Some}\ (r', \mathrm{False})$;
(iii)~every honest validator precommits $\mathrm{False}$ in one of rounds $\{0, 2, 4\}$
($\isa{precommit\_exposed}\ \mathit{st}\ \mathrm{False} = \{0, \dots, n - 1\}$), while
$|\isa{round\_precommit\_exposed}\ \mathit{st}\ r\ \mathrm{False}| \le 2f$ for every $r$ (attaining $2f$ at $r = 0$,
alongside $3f$ exposed round-0 prevotes); and
(iv)~$\isa{ts\_combine}\ \mathit{vk}\ (\mathit{realize}\ \mathrm{False})\ \mathit{psigs} = \mathrm{Some}\ \sigma$ with
$\isa{ts\_verify}\ \mathit{vk}\ (\mathit{realize}\ \mathrm{False})\ \sigma = \mathrm{True}$.
\end{athm}

\begin{athm}[\isa{round\_bound\_precommit\_signs\_before\_decision}]\label{thm:roundboundearly}
In \isa{threshold\_sig\_scheme} with $n = 3f + 1$, $1 \le k \le 2f + 1$, and $f \ge 1$, for every
$(\mathit{vk}, \mathit{sk}, \mathit{shs}) \in \mathrm{set\_spmf}\ \isa{ts\_keygen}$, block $v$, and payload constructor
$\mathit{round\_msg}$, running \isa{pre\_decide\_events f v} under \isa{tstep f True} reaches a state $\mathit{st}$
with $|\isa{corr}\ \mathit{st}| = f$ in which $\isa{dec}\ (\isa{ps}\ \mathit{st}\ q) = \mathrm{None}$ for all $q$
(while any decision in a later state must equal $v$), yet $2f + 1$ distinct seats belong to
$\isa{round\_precommit\_exposed}\ \mathit{st}\ 0\ v$ and reconstruct $\sigma$ satisfying
$\isa{ts\_verify}\ \mathit{vk}\ (\mathit{round\_msg}\ 0\ v)\ \sigma = \mathrm{True}$.
\end{athm}

\subsection{Consensus-coupled multi-slot EUF-CMA reduction}

Locale \isa{consensus\_threshold\_signing} extends \isa{single\_key\_sig} (with secret key $\mathit{sk} : \text{'m} \to
\text{'f}$ over a finite field $\text{'f}$ and finite index type $\text{'m}$) and \isa{release\_after\_decision} over
consensus outcomes $(s, m) \in \text{'slot} \times \text{'msg}$ with $m_1 \ne m_2 \implies \isa{conflict}\ (s, m_1)\
(s, m_2)$, fixing $M = |\mathit{slot\_list}| \ge 1$ distinct slots, Shamir degree $d$ with $f \le d < 3f + 1$, and
$3f + 1$ distinct nonzero evaluation points $\mathit{xs}$.

\begin{athm}[\isa{decision\_rule\_undecided\_share\_bound}, \isa{decision\_rule\_conflicting\_share\_bound}]\label{thm:expbound}
In any reachable state $\mathit{cst}$ of \isa{consensus\_threshold\_signing}:
(i)~if $\forall i.\ (s, m^*) \notin \isa{decided}\ \mathit{cst}\ i$, then $\isa{honest\_shares}\ \mathit{cst}\ (s, m^*)
= \emptyset$ and $|\isa{exposed}\ \mathit{cst}\ (s, m^*)| \le f \le d$;
(ii)~if $(s, m) \in \isa{decided}\ \mathit{cst}\ i$ and $m^* \ne m$, then in every later state $\mathit{cst}'$ no
validator decides $(s, m^*)$, $\isa{honest\_shares}\ \mathit{cst}'\ (s, m^*) = \emptyset$, and
$|\isa{exposed}\ \mathit{cst}'\ (s, m^*)| \le f$.
\end{athm}

\begin{athm}[\isa{decision\_rule\_threshold\_euf\_cma}]\label{thm:coupledred}
For every CryptHOL adversary $\mathcal{A}$ in \isa{coupled\_sign\_game} (having oracle access to \isa{CSVk},
\isa{CSStep} including up to $f$ adaptive corruptions, \isa{CSShare}, \isa{CSSign} on decided outcomes, and
\isa{CSOpen} on non-target slots), the explicit reduction $\isa{sign\_reduction}\ \mathcal{A}$ in the single-key game
\isa{euf\_cma\_game} satisfies
\[
  \isa{coupled\_euf\_adv}\ \mathcal{A} = M \cdot \isa{euf\_adv}\ (\isa{sign\_reduction}\ \mathcal{A}) .
\]
\end{athm}

\subsection{Durable pool locks, Lemma~X, trace positivity, and Rule~P}

\begin{athm}[\isa{lock\_quorums\_unique\_digest}, \isa{lock\_prevents\_two\_challenge\_pool\_fork}]\label{thm:lockfork}
In locale \isa{durable\_pool\_locks} ($3f + 1 \le n$, $|\isa{b\_corrupted}\ \mathit{st}| \le f$, uncorrupted seats lock
at most one digest per pool $\pi$, and honest signing on $(\pi, d)$ requires $n - f$ locks for $(\pi, d)$):
(i)~any two $(n - f)$ lock quorums on pool $\pi$ in a reachable state satisfy $d_1 = d_2$;
(ii)~if $(i, \pi, d_1) \in \isa{signed\_pool}\ \mathit{st}_1$ and $(k, \pi, d_2) \in \isa{signed\_pool}\ \mathit{st}_2$
for reachable states $\mathit{st}_1, \mathit{st}_2$ with a common later state $\mathit{st}$, then $d_1 = d_2$.
\end{athm}

\begin{athm}[\isa{lemma\_x\_signing\_sim}]\label{thm:lemmax}
Let $\Phi : \text{'a}\ \isa{spmf}$ be any countable sub-probability distribution over an abelian group $\text{'a}$, and
let $1 \le r \le m$. For every adaptive CryptHOL adversary $\mathcal{A} : \text{'a} \to (\text{'out}, \mathrm{nat},
\text{'a}\ \mathrm{option})\ \isa{gpv}$ receiving $S = \sum_{j < m} \varphi_j$ and querying up to $m - r$ distinct
dealer indices $< m$,
\[
  \isa{real\_dealer\_game}\ m\ r\ \Phi\ \mathcal{A} = \isa{sim\_dealer\_game}\ m\ r\ \Phi\ \mathcal{A} .
\]
\end{athm}

\begin{athm}[\isa{trace\_pow\_bounds\_max\_sq}, \isa{durable\_puncture\_no\_double\_sign},
\isa{closed\_epoch\_erases\_unused\_slots}]\label{thm:aux}
(i)~For any list $\mathit{xs}$ of nonnegative reals, $i < |\mathit{xs}|$, $B \ge 0$, and $k > 0$,
$\sum_{x \leftarrow \mathit{xs}} x^k \le B^k \implies \mathit{xs}!i \le B$.
(ii)~In \isa{durable\_puncture\_quorum}, two valid signatures at one $(\mathit{ep}, \mathit{sl})$ on $d_1 \ne d_2$ imply
$i \in \isa{p\_corrupted}\ \mathit{st}$, and $\isa{epoch\_closed}\ \mathit{st}\ i\ \mathit{ep}$ implies
$\forall \mathit{sl}.\ \neg\,\isa{holds\_leaf}\ \mathit{st}\ i\ \mathit{ep}\ \mathit{sl}$.
\end{athm}

\para{Concrete locale interpretations.} Section~5 of \isa{Threshold\_Signing.thy} discharges concrete non-trivial
instances for every locale: \isa{threshold\_sig\_scheme\_4\_instance} ($\forall k \in \{1..4\}$),
\isa{threshold\_sig\_scheme\_3f1\_instance} ($\forall f \ge 1, 1 \le k \le 3f + 1$),
\isa{consensus\_threshold\_signing\_tm\_instance} (four-validator \isa{Tendermint\_Model} over $\GF(3329)$),
\isa{durable\_pool\_locks\_board\_instance} (executable forked-board state machine \isa{bp\_step} with adaptive
corruption and Byzantine lock equivocation), and \isa{durable\_puncture\_quorum\_instance} (executable puncturing machine
\isa{pu\_step}).

\subsection{Sparse cohort dealing (Lean~4)}

The statements below are theorems of the Lean~4 module \texttt{PanZk.Bushel.SparseDealing}. The module defines its
own commutative-ring class, finite sums $\sum_{j < n}$ over $\mathrm{Fin}\ n$, powers $a^k$, binomial coefficients
$\binom{n}{k}$ by Pascal's rule, and Boolean masks $\mathrm{Fin}\ n \to \mathrm{Bool}$ for sets of seats with
cardinality $|\cdot|$; it expresses every tail bound directly as an exact natural-number cardinality inequality without
floating-point or real-analysis axioms.

\begin{athm}[\lean{iterative\_fft\_eq\_shamir\_eval}, \lean{coset\_ntt\_eval\_eq\_shamir\_eval}]\label{thm:leanntt}
Let $R$ be a commutative ring, $k$ a natural number and $\omega \in R$ with $\omega^{2^{k-1}} = -1$ ($\omega = 1$ if
$k = 0$). For every $c : \mathrm{Fin}\ 2^k \to R$ and $i < 2^k$:
(i)~\lean{iterativeFft}, which permutes $c$ by bit reversal and then applies $k$ layers of butterflies with
twiddles $(\omega^{2^{k-s-1}})^j$ in layer $s$, satisfies
$\lean{iterativeFft}\ k\ \omega\ c\ i = \sum_{j < 2^k} c_j\,(\omega^i)^j$;
(ii)~for every $\gamma \in R$, the recursive radix-2 transform \lean{radix2Ntt} of the coefficients
$c_j\gamma^j$ at index $i$ equals $\sum_{j < 2^k} c_j\,(\gamma\omega^i)^j$.
Over $\mathbb{Z}_{72057560751931393}$, \lean{omega65536\_isRadix2Root} gives $\omega = 26273432346128039$ with
$\omega^{2^{15}} = -1$.
\end{athm}

\begin{athm}[\lean{sparse\_sum\_exchangeable}, \lean{lazy\_designation\_survivor\_absorbs}]\label{thm:leanexch}
Let $G$ be a commutative ring with decidable equality, $\mathit{supp} : \mathrm{Fin}\ s \to G$ a finite support and
$w : G \to \mathbb{N}$ a weight. For $m$ dealers, a corruption mask $C$, revealed values $\mathit{rev}$, a sum $S$, a
dealer $u$ and a value $x$, let $W(u, x)$ be the sum of $\prod_{j < m} w(\varphi_j)$ over all
$\varphi \in \mathit{supp}^m$ with $\sum_{j < m} \varphi_j = S$, $\varphi_j = \mathit{rev}_j$ for every corrupted $j$,
and $\varphi_u = x$ (\lean{condWeight}).
(i)~If $u_1$ and $u_2$ are uncorrupted then $W(u_1, x) = W(u_2, x)$ for every $x$.
(ii)~If fewer than $m$ dealers are corrupted, then for every assignment $v$ of values to the dealers and every $S$
there are an uncorrupted dealer $u$ and exactly one value $\delta$ such that replacing $v_u$ by $\delta$ gives
$\delta + \sum_{j \ne u} v_j = S$.
\end{athm}

\begin{athm}[\lean{anonymous\_sortition\_128bit\_survivor\_bound}, \lean{certified\_cut\_rank\_closed},
\lean{rank\_closed\_cut\_128bit\_survivor}]\label{thm:leancut}
(i)~For all natural numbers $n, f, m$ with $3f < n$ and $81 \le m \le n$: $2^{128}\binom{f}{m} \le \binom{n}{m}$.
(ii)~Let at most $f$ of $n$ validators be corrupt and more than $f$ have voted for a cut. If every honest voter $v$
satisfies: for all tickets $t, u$ with $u$ in the cut, $t$ seen by $v$ and $t$ ranked below $u$, $t$ is in the cut;
then every ticket seen by all honest validators and ranked below a member of the cut is in the cut.
(iii)~Let at most $f$ of $n$ seats be corrupt, $3f < n$ and $81 \le m \le n$. Then $2^{128}$ times the number of
$m$-sets of seats inside the corrupt set is at most the number of $m$-sets of seats. Moreover, for every injective
ranking of the seats, every set of winners closed downward in rank, every cut of at least $m$ winners that contains
each honest winner ranked below one of its members, and every $m$-set $L$ of seats closed downward in rank: if $L$ is
not inside the corrupt set, the cut contains an honest seat.
\end{athm}

\para{Instances and $2^{-128}$ binomial tails.} The module proves each statement on concrete witnesses as well: the
eight-point transform of a fixed polynomial over $\mathbb{Z}_{72057560751931393}$ (\lean{witness\_fft8\_known\_answer}),
coset-shift order $196{,}608$ for $g = 6718053092147507$ ($g^{196608} = 1, g^{98304} = -1, g^{65536} \ne 1$;
\lean{pathB\_shift\_order\_witness}), projection modulus margin $2^{192} < q^4$ (\lean{pathB\_projection\_count}),
three dealers with weights $1, 3, 7$ of whom one is corrupted (\lean{witness\_sparse\_sum\_exchangeable\_lopsided}),
$2^{128}\binom{33{,}333}{81} \le \binom{100{,}000}{81}$ (\lean{witness\_128bit\_cohort\_100k}), and exact
natural-number $2^{-128}$ binomial-tail bounds at the $n = 100{,}000$ sortition parameters for $> 674$ total winners
(\lean{witness\_dealer\_cap\_tail\_100k\_128bit}), $< 81$ honest winners
(\lean{witness\_honest\_floor\_tail\_100k\_128bit}), and $\ge 1{,}389$ corrupt winners in the undisseminated fallback
(\lean{witness\_censored\_leader\_corrupt\_tail\_100k\_128bit}).

\section{Parameters and secondary measurements}\label{app:params}

Tables~\ref{tab:params}--\ref{tab:cohort} summarize Regime~A parameters and Core-SVP hardness, Regime~B Winternitz
trade-offs, and sparse sortition cohort scaling.

\begin{table}[ht]
\caption{Regime~A parameters, wire sizes, and Core-SVP hardness (\texttt{pathb\_params.py}, \texttt{coresvp.py}). Widths
use $V_t = 64(4^t - 1)/3$.}\label{tab:params}
\centering\footnotesize\setlength{\tabcolsep}{2.2pt}
\begin{tabular}{@{}ll@{}}
\toprule
Quantity & Value \\
\midrule
Ring \& Proth prime & $d=256$, $q=72{,}057{,}560{,}751{,}931{,}393$ ($56$~b) \\
Module \& BDLOP & $(k,\ell)=(11,11)$, $(k_0,m_r)=(9,31)$ \\
Pool \& gadget & $1+165$ cols ($55$ unif., $110$ rad-$64$), $Q\le 2^{32}$ \\
Widths & $\sigma_s=\sigma_E=8$, $\sigma_y=2^{20}$, $\sqrt{V_{37}}$, $\sqrt{V_{20}}$ \\
Trace \& norm caps & $\tau_u=2^{69}$, $\tau=256$, $\kappa=32$, $B_\infty=2^{52}-1$ \\
Regularity (\emph{REG}) & $B=2^{26}$, $\Pr[\text{bad}]<2^{-2367}$, $\eta_{2^{-256}}\le 2^{32}$ \\
MLWE ($\sigma{=}5$ / $8$) & $\beta{=}540$ ($157.7$c/$143.1$q), $560$ ($163.5$c/$148.4$q) \\
MSIS ($n{=}4$..$2{,}000$) & $\beta{=}750$..$582$ ($219.0$..$169.9$c, $198.8$..$154.2$q) \\
BDLOP ($9{\times}31$) & $\beta=579$ ($169.1$c / $153.4$q, 1-open) \\
Key, $\sigma$, partial & $19{,}760$~B, $39{,}464$~B, $75{,}306$~B \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[ht]
\caption{Regime~B isolated Zen~5 ($4{,}000$~MHz) measurements (\texttt{bench.out}, $S = 16$ slots): Winternitz
$w = 256$ versus $w = 16$ ($n = 2{,}000$ verification multiplies single-share verification by quorum $1{,}333$).}\label{tab:hashw}
\centering\footnotesize\setlength{\tabcolsep}{3.2pt}
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$n$ & Quorum & \multicolumn{2}{c}{$w = 256$ (compact)} & \multicolumn{2}{c}{$w = 16$ (fast)} \\
\cmidrule(lr){3-4}\cmidrule(lr){5-6}
 & $2f{+}1$ & $|\sigma|$ (B) & Verify & $|\sigma|$ (B) & Verify \\
\midrule
4 & 3 & 2,606 & 5.169 ms & 4,334 & 0.626 ms \\
16 & 11 & 9,478 & 19.101 ms & 15,814 & 2.301 ms \\
100 & 67 & 57,582 & 115.332 ms & 96,174 & 14.022 ms \\
2,000 & 1,333 & 1,145,076 & 2,294.561 ms & 1,912,884 & 277.723 ms \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[ht]
\caption{Cohort parameters of sparse dealing at $2^{-128}$ with $f = \lfloor (n-1)/3 \rfloor$ (\texttt{crates/pqtr-sparse}).
The last two columns omit pre-vote ticket dissemination.}\label{tab:cohort}
\centering\footnotesize\setlength{\tabcolsep}{3.2pt}
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$n$ & $f$ & $m_{\min}$ & $\mathbb{E}[M]$ & $\mathbb{E}[M_{\mathrm{hon}}]$ & $m_{\min}$ & $\mathbb{E}[M]$ \\
 & & \multicolumn{3}{c}{rank-closed cut} & \multicolumn{2}{c}{no dissemination} \\
\midrule
100 & 33 & 34 & 97.9 & 65.6 & 34 & 97.9 \\
2,000 & 666 & 78 & 357.9 & 238.7 & 551 & 1,180.8 \\
4,096 & 1,365 & 80 & 375.4 & 250.3 & 811 & 1,710.6 \\
16,384 & 5,461 & 81 & 387.4 & 258.2 & 1,204 & 2,511.5 \\
65,536 & 21,845 & 81 & 389.8 & 259.9 & 1,367 & 2,843.8 \\
100,000 & 33,333 & 81 & 390.1 & 260.0 & 1,389 & 2,888.5 \\
\bottomrule
\end{tabular}
\end{table}

\section{Rational certificate for the projection detection constant}\label{app:detect}

For a fixed sparse dealing block let $b = B'/\sqrt{41.80}$ and assume $q \ge 40b$ and $\|\mathbf{x}\|_2 \ge b$
($q/b = 89.53$ on the wide pool block, $1.36 \times 10^{12}$ on the narrow block, and $6.18 \times 10^{12}$ on the key
block). Put $u = 2.3$, $s = u/b^2$, and let $Z$ be one centred ternary row of $R$ dotted with $\mathbf{x}$. Periodizing
$\exp(-s Z^2)$ over translates by $q$ majorizes the centred exponential and has positive Fourier coefficients, while
each coordinate factor in $Z$'s characteristic function is a squared cosine in $[0, 1]$, so removing the blind shift or
dropping coordinates only increases the expected periodization.

If some coordinate has magnitude at least $b$, keep it alone (unwrapped expectation $\le (1 + e^{-u})/2$). Otherwise
keep a prefix of norm in $[b, \sqrt{2}\,b]$: Hoeffding's bounded-variable inequality gives
$\Pr[|Z| > q/4] \le 2\exp(-q^2/(64b^2)) \le 2e^{-25}$, and summing geometric tails beyond $3q/4$ (or $q/2$ in the
single-coordinate case) bounds periodic wrap corrections below $10^{-6}$. Scaling the prefix to norm $b$ with weights
$w_i = x_i^2 / b^2$ and standard normal $G$, H{\"o}lder's inequality bounds
$\mathbb{E}\prod_i \cos^2(\sqrt{u w_i / 2}\,G)$ by $\sup_{w > 0} L(w)$ where
$L(w) = \mathbb{E}|\cos(\sqrt{u w / 2}\,G)|^{2/w}$. For $w \le 1/10$, $\cos^2 t \le e^{-t^2}$ on $|t| \le \pi/2$ gives
$L(w) \le 1/\sqrt{3.3} + \Pr[|G| > 4.62] < 0.550488$. For $1/w = k + a$ ($1 \le k \le 9, a \in [0, 1]$), exponent
convexity bounds $L(w) \le (1 - a)C_k(w) + a C_{k+1}(w)$ with
$C_k(w) = 4^{-k}\sum_{j=0}^{2k}\binom{2k}{j} e^{-u w (k-j)^2}$; enclosing $e^{-t}$ by $(1 - t/2^{32})^{2^{32}}$ and
$(1 + t/2^{32})^{-2^{32}}$ with outward rounding across $512$ cells per $k$ ($4{,}608$ rational cells in
\texttt{pathb\_params.py}) certifies $L(w) < 0.550355$, hence single-row expectation $\le 0.550491$ and
$e^{2.3 \cdot 41.80}(0.550491)^{384} < 2^{-192}$ over $384$ rows.

\end{document}